\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp Poisson and Bernoulli bounds for adaptive trials at stopping times}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title[Poisson and Bernoulli bounds for adaptive trials]{Sharp Poisson and Bernoulli bounds for adaptive trials at stopping times}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\hypersetup{pdfkeywords={adaptive sampling, Poisson binomial distribution, convex order, martingale bounds, stopping times, anytime concentration}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
Consider an adapted process in $[0,1]$. At a stopping time, count its payoff only if the sum of the conditional means is at most $\mu$ and the sum of their squares is at least $\beta$. We identify the sharp comparison law over all horizons for increasing convex payoffs with nonnegative third differences. It consists of $\lfloor\beta\rfloor$ certain successes, one Bernoulli variable and an independent Poisson variable. A finite horizon admits an attained Poisson binomial comparison. For binary trials with fixed predictable power sums we give sharp conditional higher convex order bounds, equality policies and total variation estimates.
\end{abstract}
\maketitle

\section{The comparison}
Let $X_i\in\{0,1\}$ be adapted to $(\mathcal F_i)_{i=0}^n$ and let
$p_i=\E(X_i\mid\mathcal F_{i-1})$. Put $S_t=\sum_{i\le t}X_i$.
For $m\ge2$ write $v(p)=(p,p^2,\ldots,p^{m-1})$. Assume
\begin{equation}\label{budget}
 \sum_{i=1}^n v(p_i)=b\quad\text{almost surely}
\end{equation}
for a deterministic vector $b$. For $m=3$ this prescribes the compensator $b_1$ and the predictable quadratic variation $b_1-b_2$ of the compensated sum at time $n$. The probabilities themselves may depend on all earlier outcomes.

For a list $q$ let $B(q)$ denote a sum of independent Bernoulli variables with parameters $q$. A list of length $r$ is feasible at $c$ if $\sum_j v(q_j)=c$. The independent comparison of Mani and Mittal \cite[Corollary 3.2]{MM} gives two sorted lists $q_r^\pm(c)$ that simultaneously minimize and maximize
$\E g(B(q))$ for all $\Delta^m g\ge0$, where $\Delta g(j)=g(j+1)-g(j)$. The power sum constraints are equivalent to prescribing the first $m-1$ ordinary moments of $B(q)$, since $\E\binom{B(q)}{j}$ is the $j$th elementary symmetric function of $q$. For $r<m$, Newton's identities determine the list, including the empty list. For $m=2$ the upper comparison goes back to Hoeffding \cite{H}.

\begin{theorem}\label{main}
Set $c_t=b-\sum_{i\le t}v(p_i)$. For any function $f$ on $\{0,\ldots,n\}$ with $\Delta^m f\ge0$, define
\[
 V_t^\pm=\left.\E f(s+B(q_{n-t}^\pm(c)))\right|_{s=S_t,\ c=c_t}.
\]
Then $V^+$ is a supermartingale and $V^-$ is a submartingale. For every stopping time $\tau\le n$,
\[
 V^-_\tau\le\E(f(S_n)\mid\mathcal F_\tau)\le V^+_\tau .
\]
Both bounds are attainable from every feasible state. If $\Delta^m f>0$ wherever defined, equality at time zero in the upper or lower expectation bound holds if and only if the realized probability list is a permutation of the corresponding extremal list almost surely.
\end{theorem}

\begin{proof}
The lists can be chosen measurably. On the compact set of sorted lists of a given length, maximize or minimize the continuous payoff $\E 2^{B(q)}$ on each closed fibre. The extrema are unique by the strict independent comparison. The value functions are respectively upper and lower semicontinuous on the feasible set, by compactness. The optimizer graphs are Borel with singleton sections, hence give Borel maps by the Borel isomorphism theorem \cite[Theorem 15.1]{K}.

At time $t<n$, the probability $p=p_{t+1}$ and budget $c_{t+1}=c_t-v(p)$ are already known. The residual list is feasible almost surely by \eqref{budget}. Conditional expectation gives
\[
 \E(V_{t+1}^+\mid\mathcal F_t)
 =\left.\E f(s+B((p,q_{n-t-1}^+(c-v(p)))))
 \right|_{s=S_t,\ c=c_t}.
\]
The concatenated list belongs to the fibre at $c_t$. The independent comparison applied to the translate of $f$ proves the upper inequality. Minimization gives the other one. At time $n$ both processes equal $f(S_n)$, proving the stopped inequalities. Independent continuation along the indicated list realizes each endpoint.

Under strict differences, equality of the initial and final expectations forces every one-step comparison to be an equality. By uniqueness, each step removes an entry from the current extremal multiset and leaves the extremal multiset at the next state. Conversely, if the realized list is a permutation of a prescribed deterministic list $q$, then for $z>0$ the process
\[
 M_t(z)=z^{S_t}\prod_{i\le t}(1+(z-1)p_i)^{-1}
\]
is a martingale with deterministic terminal denominator. Thus $S_n$ has the generating polynomial of $B(q)$, proving sufficiency.
\end{proof}

\section{Two budgets and a tail bound}
For $m=3$ the law used in the upper bound needs just one square root. The following computation also gives a proof of the independent input in this case.
\begin{proposition}\label{proposition1}
Put $a=n-b_1$ and $d=n-2b_1+b_2$. If $a=0$ every trial succeeds. Otherwise put $k=\lceil a^2/d\rceil$. The maximizing probabilities are $1$ minus the following deficits, with zeros appended to length $n$. For $k=1$ take the single deficit $a$. For $k\ge2$ take
\[
 \underbrace{u,\ldots,u}_{k-1},w,\qquad
 u=\frac{a+\sqrt{(kd-a^2)/(k-1)}}{k},\qquad
 w=a-(k-1)u.
\]
The minimizing probabilities are given by the same list formula applied to $(b_1,b_2)$ directly as probabilities.
\end{proposition}
\begin{proof}
Fix a strict test. Changing three probabilities with fixed first two power sums changes its expectation by the change in their product times the expected third difference over the other trials. Thus one wants to minimize the product of any three deficits. If three positive deficits $x\le y<z$ occur, increase $y$ slightly while keeping their sum and sum of squares fixed. The outer roots are distinct, and implicit differentiation gives
$x'=-(z-y)/(z-x)$ and $z'=-(y-x)/(z-x)$.
The derivative of the product is $(y-x)(y-z)$, as follows also by evaluating the cubic with the moving roots at $y$. After the initial instant it is strictly negative, and the largest entry does not increase. This contradicts optimality. Hence all positive deficits but possibly the smallest are equal. For $k$ positive deficits this gives $k-1<a^2/d\le k$, and solving gives the formula. Weak tests follow by adding $\varepsilon 2^j$ and passing to the limit. Complementing trials and negating the reflected test gives the minimum.
\end{proof}

For integers $2\le h\le n$, write $B^+=B(q_n^+(b))$. Since the sequence $\binom{(j-l)_+}{2}$ has nonnegative third differences, the preceding results give
\[
 \Prob(S_n\ge h)\le
 \min_{0\le l\le h-2}
 \frac{\E\binom{(B^+-l)_+}{2}}{\binom{h-l}{2}}.
\]
For $n=4$, $b_1=2$, $b_2=3/2$, the deficits are $5/6,5/6,1/3,0$. Taking $h=4$ and $l=2$ gives the sharp upper probability $1/54$. With only the first budget, equal probabilities give $1/16$. More generally, early stopping at a target number of successes is covered by appending trials of probability zero whenever the budgets have been spent.

\section{Two inequalities at an arbitrary stopping time}

Now let $0\le X_i\le1$ be adapted, with $p_i=\E(X_i\mid\mathcal F_{i-1})$, without imposing deterministic totals. Set
\[
 M_t=\sum_{i\le t}p_i,\qquad Q_t=\sum_{i\le t}p_i^2,\qquad
 A_t=\{M_t\le\mu,\ Q_t\ge\beta\}.
\]
Here $\mu\ge0$ and $0\le\beta\le\lfloor\mu\rfloor+(\mu-\lfloor\mu\rfloor)^2$. The upper limit is necessary since concentrating mass into entries of size one and a single remainder maximizes the sum of squares. The square constraint records heterogeneity of the conditional means. For binary trials $M_t-Q_t$ is the predictable quadratic variation of $S-M$.

\begin{theorem}\label{anytime}
Write $l=\lfloor\beta\rfloor$, $a=\sqrt{\beta-l}$ and
\[
 Z=l+\operatorname{Bernoulli}(a)+\operatorname{Poisson}(\mu-l-a)
\]
with independent summands. Let $f$ be a finite, nonnegative, nondecreasing convex function on $[0,\infty)$ with $\Delta^3 f(x)\ge0$ for every real $x\ge0$. Then
\begin{equation}\label{arbitrary}
 \sup \E\!\left[f(S_\tau)1_{A_\tau}\right]=\E f(Z),
\end{equation}
where the supremum runs over all such processes and almost surely finite stopping times, allowing the value $+\infty$. Even independent binary trials at deterministic finite times give this supremum.

For a horizon $n\ge1$ let $u=\min(n,\mu)$, $v=\max(\beta,u^2/n)$. If $v>\lfloor u\rfloor+(u-\lfloor u\rfloor)^2$ the event is impossible up to $n$. Otherwise for $\tau\le n$ the supremum is attained and equals $\E f(B_n)$, where $B_n$ is the maximizing law of Proposition~\ref{proposition1} for power sums $(u,v)$.
\end{theorem}
\begin{proof}
First optimize over independent Bernoulli lists of length $n$ with sum at most $\mu$ and square sum at least $\beta$. Increasing coordinates until their sum is $u$ is feasible and only increases the payoff. If the square sum exceeds $v$, transfer mass toward the common average until the square sum equals $v$. It increases the expectation of every convex payoff, as follows directly by pair averaging. With the other sum $R$ fixed in law, the contribution depending on a pair $x,y$ is
\[
 (x+y)\E\Delta f(R)+xy\E\Delta^2 f(R).
\]
At fixed sum this increases when the pair becomes more equal. To implement the desired change without a decomposition theorem, repeatedly transfer from an entry above the average to one below it until one reaches the average, stopping earlier if the target square sum is reached. Now apply Proposition~\ref{proposition1}. The same list maximizes every translate $f(s+\cdot)$, $s\ge0$.

With $n-t$ trials left use the corresponding maximizing independent list for the residual bounds $\mu-M_t$ and $\beta-Q_t$, replacing a negative lower bound by zero. Let $V_t$ be the expectation of $f(S_t+\cdot)$ under that list, zero for infeasible residual bounds, using the empty list at zero remaining trials. The explicit formulas give measurability. If the next residual bounds are infeasible then $V_{t+1}=0$. Otherwise they and their maximizing list are known at time $t$, because $p_{t+1}$ is predictable. Convexity bounds the conditional payoff from $X_{t+1}$ by the chord through zero and one. This replaces it by an independent Bernoulli variable of parameter $p_{t+1}$ preceding that list. The concatenated list satisfies the present inequalities. Thus $V$ is a nonnegative supermartingale. On $A_t$ a zero continuation is feasible, so $V_t\ge f(S_t)1_{A_t}$. Stopping proves the finite upper bound and using the independent list at time $n$ attains it.

For large $n$, the maximizing list has sum $\mu$ and square sum $\max(\beta,\mu^2/n)$. By Proposition~\ref{proposition1} it consists of $l_n$ ones, at most one exceptional probability $a_n$, and a common probability $x_n$ elsewhere. Use one of the common entries if there is no exception. Since $l_n\le\mu$, we have $x_n=O(1/n)$. Along any subsequence where $l_n$ is fixed and $a_n$ converges, the limits satisfy
\[
 l_*+a_*^2=\beta,\qquad (n-l_n-1)x_n\longrightarrow\mu-l_*-a_*.
\]
The two possible descriptions at an integral $\beta$ differ only by counting a certain success separately. The binomial limit therefore gives $B_n\Rightarrow Z$.

The finite suprema increase with $n$ by appending zeros. To pass to possibly fast growing payoffs, first replace $f$ beyond an integer $K$ by a continuation on the integers with third differences zero from index $K$ onward, retaining its values through $K+2$. The resulting sequences $f_K$ are nonnegative, increasing and convex on the integers with nonnegative third differences. They increase pointwise to $f$ there, since the second differences are capped at $\Delta^2f(K)$. For independent binary lists the finite comparison uses only these discrete properties, so $\E f_K(B_n)$ increases in $n$. Its limit is $\E f_K(Z)$ by quadratic growth and $\E e^{B_n}\le\exp((e-1)\mu)$. Taking the suprema over $n,K$ in either order gives $\sup_n\E f(B_n)=\E f(Z)$. Finally apply the finite comparison to $\tau\wedge n$ and use Fatou's lemma. This proves \eqref{arbitrary}.
\end{proof}

\begin{corollary}\label{cross}
For $h>0$,
\[
 \Prob\{\exists t\ge1:\ S_t\ge h,\ M_t\le\mu,\ Q_t\ge\beta\}
 \le \inf_{b<h}\frac{\E(Z-b)_+^2}{(h-b)^2}.
\]
For $1\le t\le n$ the same bound holds with $B_n$ when the finite constraints are feasible. Otherwise the crossing probability is zero. For any $\theta>0$ the unbounded-horizon probability is also at most
\[
 e^{-\theta(h-l)}(1+a(e^\theta-1))
                  \exp((\mu-l-a)(e^\theta-1)).
\]
\end{corollary}
\begin{proof}
Stop at the first crossing meeting both constraints, capped at $n$. Apply Theorem~\ref{anytime} with $(x-b)_+^2$ or $e^{\theta x}$ and let $n$ grow. The first payoff has nondecreasing second derivative away from its knot, so its second forward differences are nondecreasing by integration.
\end{proof}

Truncated quadratic majorants are used in the Bernoulli comparisons of Bentkus \cite{Be} and in the confidence sequences of Kuchibhotla and Zheng \cite{KZ}. Here the reference law changes with the two predictable sums, and the restrictions need hold only at the crossing. Its exponential bound improves on the Poisson bound of mean $\mu$ whenever $\beta>0$, since $\theta<e^\theta-1$ and $\log(1+a(e^\theta-1))\le a(e^\theta-1)$ with strict inequality for $a>0$. For instance if $\mu=2$ and $\beta=3/2$, the Poisson component has mean $1-1/\sqrt2$. For the four-trial example above, taking $b=3$ and $h=4$ still gives the attainable probability $1/54$ when both fixed totals are relaxed to the indicated inequalities.

\section{Sharp stability for all events}
Return to binary trials satisfying \eqref{budget}.
For $2\le m\le n$ fix either extremal list $q=q_n^\pm(b)$ and set
\[
 D=\frac1m\left|\sum_i q_i^m-\E\sum_i p_i^m\right|.
\]
\begin{theorem}\label{theorem2}
For every subset $A\subseteq\{0,\ldots,n\}$,
\[
 \left|\Prob(S_n\in A)-\Prob(B(q)\in A)\right|\le 2^{m-1}D.
\]
For upper tails $A=\{h,\ldots,n\}$ the constant improves to
$\binom{m-1}{\lfloor(m-1)/2\rfloor}$. Both constants are best
possible for each $m$.
\end{theorem}
\begin{proof}
Write $e_j(p)$ for the elementary symmetric polynomials in the
realized probabilities. In the identity
\[
 \E\left[\frac{(1+t)^{S_n}}{\prod_i(1+tp_i)}\right]=1
\]
the denominator coefficients $e_j(p)$ for $j<m$ are deterministic
by Newton's identities. Comparing coefficients successively through
degree $m$ gives $\E\binom{S_n}{j}=\E e_j(p)$ for $j\le m$.
Indeed the ratio has mean-zero coefficients of all positive degrees,
and multiplying back through degree $m$ pairs each such coefficient
with a deterministic factor. The finite-order expansions have uniformly
bounded remainders near zero. Newton's identity at order $m$ now gives
\[
 D=\left|\E\binom{B(q)}m-\E\binom{S_n}m\right|.
\]
Apply Theorem~\ref{main} to $L\binom{j}m\pm1_A(j)$, where
$L=\|\Delta^m1_A\|_\infty$. The positive and negative binomial
coefficients in the difference each have total magnitude $2^{m-1}$.
For a tail the alternating partial sum is a signed binomial coefficient
of order $m-1$, by Pascal's identity.

For sharpness take $n=m$ and distinct interior probabilities.
Perturbing the constant coefficient of their monic root polynomial
slightly in either direction preserves real roots in $(0,1)$ and the
first $m-1$ power sums, so the original list is nonextremal.
Its generating polynomial differs from either extremal polynomial by
$\pm D(z-1)^m$. A parity event and a central upper tail attain
the two constants, respectively.
\end{proof}

\section*{Threshold errors at fixed predictable variance}
A threshold payoff can fall outside the difference cone of
Theorem~\ref{main}. Theorem~\ref{theorem2} controls every event
through a power sum defect. For a single threshold at large variance,
a different scale is suggested by Bolthausen's martingale central
limit theorem (1982). Write $\Phi$ and $\phi$ for the standard normal
distribution function and density. For $m=3$ let
\[
 K(V)=\sup_{n,b,(p_i),x}
 \left|\Prob\{S_n\le b_1+x\sqrt V\}-\Phi(x)\right|,
\]
over binary experiments satisfying \eqref{budget} with
$b_1-b_2=V$ and $x\in\mathbb R$. In a Gaussian approximation to
the remaining trials, the first asymmetric term involves
$(1-2p_i)\phi''$ at the residual threshold. Tracking the sign of
this derivative would replace cancellation by an absolute integral.
The issue is whether a policy can do this on successive variance
scales while both terminal budgets remain deterministic.

\begin{slateconjecture}
The sharp threshold error satisfies
\[
 \lim_{V\to\infty}\frac{\sqrt V}{\log V}\,K(V)
 =\frac{\phi(0)}6\int_{\mathbb R}|\phi''(u)|\,du
 =\frac{e^{-1/2}}{3\pi}.
\]
\end{slateconjecture}

\begin{slatequestion}
Fix $0<\eta<1/2$, require $\eta\le p_i\le1-\eta$, and prescribe
$b_1=n/2$ and $V=vn$ with $\eta(1-\eta)<v<1/4$. What is the
sharp coefficient of $(\log V)/\sqrt V$ in the resulting supremum?
Does it depend on $v$ even in the interior of this interval?
\end{slatequestion}

\begin{slatequestion}
For binary trials let $P^*(h,\mu,\beta)$ be the supremum of the
crossing probability in Corollary~\ref{cross}. Along integer triples
with $\mu\to\infty$, $\beta/\mu\to a\in(0,1)$ and $h/\mu\to r>1$,
does
\[
 \frac{P^*(h,\mu,\beta)}
 {\Prob\{\operatorname{Pois}(\mu-\beta)\ge h-\beta\}}
\]
have a limit depending only on $(a,r)$? What is the sharp factor
when the quadratic budget need hold only at the crossing?
For the compensator constraint alone see arXiv:2612.33035.
\end{slatequestion}

\end{document}